\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{5b563f854bd6f09c8d94b4a3dec5152932d2c6197114e2ee9f753177bc611567}

\newcommand{\N}{\mathbb N}
\newcommand{\card}[1]{\##1}
\newcommand{\out}{\operatorname{out}}
\newcommand{\cst}{\operatorname{cost}}
\newcommand{\V}{V_q}

\title{Interpolation, output counts and one bit of advice for zero-test decision trees with degree costs}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Zero-test decision trees with degree costs}

\hypersetup{
  pdftitle={Interpolation, output counts and one bit of advice for zero-test decision trees with degree costs},
  pdfauthor={Yifeng Li},
  pdfsubject={A zero-test decision tree tests at each node whether a polynomial vanishes and pays its total degree on every nonzero reply. On any finite set where the output is injective and the cost at most m, every function agrees with a polynomial of total degree at most m. On K\textasciicircum d with \#K = q, at most as many outputs occur at cost at most m as there are a in \{0, ..., q-1\}\textasciicircum d with sum at most m, one bit of advice at most doubles this, and identifying every point costs at least d(q-1)q\textasciicircum d/2 in total. Affine tests attain each bound. All statements are proved in Lean 4.},
  pdfkeywords={decision trees, polynomial tests, finite fields, interpolation, search with advice, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
A zero-test decision tree tests at each node whether a polynomial vanishes and pays its total
degree on every nonzero reply. On any finite set where the output is injective and the cost at most
$m$, every function agrees with a polynomial of total degree at most $m$. On $K^d$ with $\card K=q$, at most as
many outputs occur at cost at most $m$ as there are $a\in\{0,\dots,q-1\}^d$ with sum at most $m$,
one bit of advice at most doubles this, and identifying every point costs at least $d(q-1)q^d/2$ in
total. Affine tests attain each bound. All statements are proved in Lean~4.
\end{abstract}


This note registers the five theorems of batch \texttt{B0086} of \cite{clarelab2026math}. They
concern decision trees that identify a point of $K^d$ by asking whether polynomials vanish at it.
Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

\emph{Zero-test decision trees.} Let $K$ be a field and $\sigma$ and $O$ sets; as in the Lean
statements, $K$, $\sigma$ and $O$ lie in one universe. A \emph{decision tree} on $K^\sigma$ with
leaves in $O$ is either a leaf labelled by an element $o\in O$, or a node labelled by a polynomial
$P\in K[\sigma]$ with two decision trees $T_0$ and $T_1$ below it. Its output and its cost at
$x\in K^\sigma$ are defined recursively: a leaf labelled $o$ has output $o$ and cost $0$; a node
with $P$, $T_0$ and $T_1$ has the output and the cost of $T_0$ at $x$ if $P(x)=0$, and the output of
$T_1$ at $x$ and the cost $\deg P+\cst_{T_1}(x)$ if $P(x)\ne0$, where $\deg$ is the total degree.
We write $\out_T(x)$ and $\cst_T(x)$. The tree has \emph{affine tests} if every polynomial at its
nodes has total degree at most $1$. We write $K^d$ for $K^{\{1,\dots,d\}}$, and for $q,d,m\in\N$
\[
  \V(d,m)=\card\{a\in\{0,\dots,q-1\}^d : a_1+\dots+a_d\le m\}.
\]

\begin{theorem}[Interpolation on sets separated by a zero-test decision tree with degree costs]\label{thm:interp}
Let $K$ be a field, $\sigma$ and $O$ sets, $T$ a decision tree on $K^\sigma$ with leaves in $O$,
$m\in\N$ and $S\subseteq K^\sigma$ a finite set such that $\out_T$ is injective on $S$ and
$\cst_T(s)\le m$ for every $s\in S$. Then for every function $f\colon K^\sigma\to K$ there is a
polynomial $P\in K[\sigma]$ of total degree at most $m$ with $P(s)=f(s)$ for every $s\in S$.
\end{theorem}
% Lean: B0086.R0192 (B0086/Verify.lean)

\begin{theorem}[Number of outputs at points of bounded cost]\label{thm:count}
Let $K$ be a finite field with $q$ elements, $O$ a set, $d,m\in\N$ and $T$ a decision tree on
$K^d$ with leaves in $O$. Then
\[
  \card\{\out_T(x) : x\in K^d,\ \cst_T(x)\le m\}\le\V(d,m).
\]
\end{theorem}
% Lean: B0086.R0193 (B0086/Verify.lean)

\begin{theorem}[A zero-test decision tree with affine tests attains the output bound at every cost bound]\label{thm:attain}
Let $K$ be a finite field with $q$ elements, $d\in\N$ and $\iota\colon K\to\{0,\dots,q-1\}$ a
bijection. There is a decision tree $T$ on $K^d$ with leaves in $K^d$ and affine tests such that
$\out_T(x)=x$ and $\cst_T(x)=\iota(x_1)+\dots+\iota(x_d)$ for every $x\in K^d$, and
$\card\{x\in K^d : \cst_T(x)\le m\}=\V(d,m)$ for every $m\in\N$.
\end{theorem}
% Lean: B0086.R0194 (B0086/Verify.lean)

\begin{theorem}[One bit of advice at most doubles the points identified within each cost bound]\label{thm:advice}
Let $K$ be a finite field with $q$ elements and $d\in\N$.
\begin{enumerate}
\item For all decision trees $T_0,T_1$ on $K^d$ with leaves in $K^d$, every map
  $\beta\colon K^d\to\{0,1\}$ and every $m\in\N$,
  \[
    \card\{x\in K^d : \out_{T_{\beta(x)}}(x)=x,\ \cst_{T_{\beta(x)}}(x)\le m\}
    \le\min\bigl(q^d,2\V(d,m)\bigr).
  \]
\item There are decision trees $T_0,T_1$ on $K^d$ with leaves in $K^d$ and affine tests such that
  $\out_{T_0}(x)=\out_{T_1}(x)=x$ and $\cst_{T_0}(x)+\cst_{T_1}(x)=d(q-1)$ for every $x\in K^d$, and
  for every $m\in\N$
  \[
    \card\{x\in K^d : \min\bigl(\cst_{T_0}(x),\cst_{T_1}(x)\bigr)\le m\}=\min\bigl(q^d,2\V(d,m)\bigr).
  \]
\end{enumerate}
\end{theorem}
% Lean: B0086.R0195 (B0086/Verify.lean)

\begin{theorem}[Least total cost of a zero-test decision tree that identifies every point]\label{thm:total}
Let $K$ be a finite field with $q$ elements and $d\in\N$.
\begin{enumerate}
\item Every decision tree $T$ on $K^d$ with leaves in $K^d$ and $\out_T(x)=x$ for every $x\in K^d$
  satisfies
  \[
    d(q-1)q^d\le2\sum_{x\in K^d}\cst_T(x),
  \]
  and $\cst_T(x)\ge d(q-1)$ for some $x\in K^d$.
\item Some decision tree $T$ on $K^d$ with leaves in $K^d$ and affine tests has $\out_T(x)=x$ for
  every $x\in K^d$ and $2\sum_{x\in K^d}\cst_T(x)=d(q-1)q^d$.
\end{enumerate}
\end{theorem}
% Lean: B0086.R0196 (B0086/Verify.lean)

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:count,thm:advice}.} For a finite field $K$ with $q$ elements and adaptive
searches for a point of $K^d$ that ask whether it lies in an affine subspace, with the cost counted
as the number of negative replies, \cite[lines~15 to 28]{YakovenkoProducts} states that for a
uniformly distributed hidden point and at most $b$ bits of advice the probability of a correct
output with at most $h$ negative replies is at most $\min\{1,2^b\V(d,h)/q^d\}$. New are the tests by
arbitrary polynomials with the total degree as the cost of a nonzero reply, the count of all
outputs in \cref{thm:count}, and in \cref{thm:advice}(b) two trees with affine tests that attain the
bound for one bit of advice at every cost bound. \Cref{thm:interp} is new.

\emph{\Cref{thm:attain}.} The same work states \cite[line~30]{YakovenkoProducts} that without
advice the search through one coordinate at a time, in a fixed order of guesses, attains its bound
for every $h$. \Cref{thm:attain} gives this tree in the present model, with its cost at every point.

\emph{\Cref{thm:total}.} For the same affine searches, \cite[line~11]{YakovenkoProducts} states that
a procedure that identifies every point has at least $d(q-1)$ negative replies at some point, and
\cite[line~30]{YakovenkoProducts} that the least expected number of negative replies on a uniformly
distributed point is $d(q-1)/2$. New in \cref{thm:total} are the polynomial tests with degree costs.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0086} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0086}{\texttt{\rev}}. The file
\path{batches/B0086/B0086/Statements/Main.lean} defines decision trees, their output, their cost and
affine tests as \texttt{B0086.DecisionTree}, \texttt{B0086.DecisionTree.output},
\texttt{B0086.DecisionTree.cost} and \texttt{B0086.DecisionTree.AffineTests}, the number $\V(d,m)$
as \texttt{B0086.boundedSumCount}, and the statements of
\cref{thm:interp,thm:count,thm:attain,thm:advice,thm:total} as the propositions
\texttt{B0086.Statements.InterpolationOnSeparatedSets},
\texttt{B0086.Statements.OutputCountBound},
\texttt{B0086.Statements.AffineTestTreeOptimal},
\texttt{B0086.Statements.OneBitAdvice} and
\texttt{B0086.Statements.TotalCostBound}. The file \path{batches/B0086/B0086/Verify.lean} proves
them as the theorems \texttt{B0086.R0192}, \texttt{B0086.R0193}, \texttt{B0086.R0194},
\texttt{B0086.R0195} and \texttt{B0086.R0196} and prints their axioms: each depends on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} only. The batch is built with
Lean~4 version~4.36.0 and Mathlib at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit 5b563f85},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@misc{YakovenkoProducts,
  author={Yakovenko, Anatoly},
  title={Recovering a Hidden Binary Product from Projected Equality Tests},
  howpublished={GitHub repository aeyakovenko/3sat, file \path{extracting-products-from-projected-equality-queries.md}, commit 4ca1252d},
  date={2026-11-25},
  url={https://github.com/aeyakovenko/3sat/blob/4ca1252d25199288d701ad112b1ee2ee988d1a7d/extracting-products-from-projected-equality-queries.md}
}

\end{document}